%% file: c142_manuscript.tex
\documentclass[10pt,twocolumn]{article}
\usepackage[letterpaper,margin=0.72in,columnsep=0.25in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,booktabs,array,tabularx,graphicx}
\IfFileExists{newtxtext.sty}{\usepackage{newtxtext,newtxmath}}{\usepackage{txfonts,mathrsfs}}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{cleveref}
\graphicspath{{figures/}}
\hypersetup{pdftitle={Seventh-order information and stability limits for single-port cubic waves},pdfauthor={Mark Gladden},pdfsubject={Single-port cubic waves: exact information, coefficient instability, and partial formal scope}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\dist}{dist}

\newcommand{\R}{\mathbb R}

\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}
\newcommand{\W}{\mathcal W}
\newcommand{\cZ}{\mathcal Z}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\ip}[2]{\left\langle#1,#2\right\rangle}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\PB}[2]{\left\{#1,#2\right\}}

\title{Seventh-order information and stability limits\\for single-port cubic waves}
\author{Mark Gladden\\\small EQP AI, independent research laboratory\\\small\href{https://eqp.ai}{eqp.ai}}
\date{7 November 2026}
\begin{document}
\twocolumn[\maketitle
\begin{abstract}
We study a cubic wave equation on a closed Riemannian manifold, driven and observed through one fixed smooth spatial profile. Only the temporal input varies. Under simple spectrum, a nonnegative cyclic port, and nonzero overlap of the port and cubic coefficient, the first and seventh response derivatives on all temporal directions and every finite horizon determine the metric, linear potential, and port up to a common isometry. They also determine the cubic coefficient on the closure of the positive-port region. The key step extracts a signed weighted quartic of linearized wave configurations from a finite Hamiltonian observation word. A positive-ground-state transform turns its polarization into local multiplication, and wave unique continuation extends the resulting marked isometry globally. At fixed geometry, the seventh derivative alone also distinguishes pointwise ordered cubic coefficients, including changes outside the port. A separate finite-time result concerns coefficient recovery with the geometry, potential, and port known. On flat two- and three-dimensional tori with fixed Gevrey envelopes, a real pair of opposite hidden oscillations has stretched-exponentially close full nonlinear responses on a common small \(L^1\) input ball, even for a calibrated cyclic port. An exact cancellation of even modulation indices controls every nonlinear order. The resulting pairs rule out uniform H\"older coefficient estimates on admissible Sobolev classes containing them and give a logarithmic deterministic minimax lower bound. Seventh order is sufficient for the exact-data construction; its minimality is not asserted.
\end{abstract}
\vspace{0.6em}
\begin{center}\footnotesize The exact data classes, analytic assumptions, and accepted formal scope are specified in Sections~\ref{sec:model}, \ref{sec:instability}, and \ref{sec:verification}.\end{center}
\vspace{0.6em}]

\section{Introduction}\label{sec:intro}
Can one fixed actuator and one collocated scalar receiver reveal the geometry of a nonlinear wave medium? Linear response records a spectral measure, but eigenvalues and scalar coupling strengths do not by themselves expose multiplication of spatial functions. A pointwise cubic law couples these functions. We ask which part of that coupling can be recovered by temporal modulation of a single spatial profile, and how accurately coefficients can be distinguished with a fixed observation time and input budget.

The paper has two main mechanisms. For exact data, a finite combination of Hamiltonian observation brackets cancels all state-quadratic terms and leaves a signed quartic plus a constant. Four variations of the preparation input then isolate the quartic of the \emph{linearized} endpoint state. The bracket representation requires three further input variations, so the measured amplitude order is seven. The first response supplies a spectral identification and a dense family of such linearized states. Polarization, a positive ground state, and unique continuation then turn this information into geometry. This route uses arbitrary temporal directions and arbitrarily long finite horizons; it supplies no uniform control-cost or finite-experiment bound.

For finite-time data, the second mechanism is exact parity cancellation. Opposite oscillatory changes of the cubic coefficient produce nonlinear solutions whose difference contains only odd, nonzero modulation indices. A fixed smooth receiver suppresses those components. A contraction in an auxiliary sequence space gives a common input radius and controls the \emph{whole nonlinear response}, rather than a finite Taylor truncation. The two results concern complementary inverse problems: geometric and visible-coefficient determination in the first case, and instability of cubic-coefficient recovery at known geometry in the second. General injectivity for unordered hidden coefficients is not proved. Pointwise ordered coefficients form a separate class that the seventh derivative alone does determine globally.

\subsection{Relation to existing inverse problems}
Nonlinearity as a source of geometric information is established in inverse wave problems. Kurylev, Lassas, and Uhlmann reconstruct geometry from interacting nonlinear waves~\cite{KLU}. Tzou's single-point observation theorem permits sources varying throughout a spatial neighborhood and identifies three-dimensional metric balls from finite-time data~\cite[Theorem~1.1]{Tzou}. Here every physical source has the fixed spatial form \(b(x)f(t)\), and the receiver is the average against the same \(b\). Our simple-spectrum and cyclicity assumptions, all-horizon data, unknown potential, and signed cubic coefficient are also different. A comparison therefore has to specify the experiment and hypotheses, rather than count receivers alone.

The Hamiltonian observation framework is classical~\cite{Schaft82,SchaftDynamics,SchaftCrouch}. The specific ingredient here is the finite cancellation and its passage to an actual seventh derivative of the wave response. Finite-dimensional realization theorems do not supply that continuum passage. Likewise, function-space rigidity, positive-ground-state methods, and local spectral reconstruction are established tools~\cite{Arendt,Lu,KOP,Helin}. The role of the nonlinear data is to supply the local function algebra needed to use them while preserving the initially recovered marking.

The instability result is related to smoothing mechanisms in inverse problems~\cite{KRS} and to real-potential and explicit complex-carrier constructions~\cite{Isaev}. Busch, Lassas, Oksanen, and Salo prove exponential instability for a linear wave potential observed through a local source-to-solution map in an obstacle shadow~\cite[Theorem~1.1]{BLOS}. Our medium is a flat torus without an obstacle, the unknown multiplies the cubic term, and the data norm is scalar \(C[0,T]\) output over an \(L^1\) temporal-input ball. Conversely, Chen, Lu, and Zhang prove H\"older stability for simultaneous linear and cubic coefficients with spatially variable sources and local field-valued Sobolev observations~\cite[Theorem~1.1]{ChenLuZhang}. The distinct measurement norms and admissible classes explain why those estimates do not conflict with the present bound.

Section~\ref{sec:model} states the exact-data results and separates the three inverse questions in Table~\ref{tab:scope}. Sections~\ref{sec:quartic}--\ref{sec:geometry} give the quartic extraction and geometric proof, Section~\ref{sec:ordered} treats ordered coefficients, and Section~\ref{sec:instability} proves the finite-time obstruction. The appendices contain the exact word certificate, analytic details, and smooth-profile variants. Restricted finite-dimensional recovery studies and historical numerical diagnostics are retained in the companion notes.

\section{Experiment and exact information}\label{sec:model}
Let \((M,g)\) be a connected, closed, smooth Riemannian manifold of dimension \(d=2\) or \(3\). The real functions \(V,a,b\) are smooth, and
\begin{equation}\label{eq:model}
\begin{aligned}
q_{tt}+Aq+a q^3&=bf(t),\qquad A=-\Delta_g+V>0,\\
q(0)=q_t(0)&=0,\qquad
Y_a(f)(t)=\ip{b}{q(t)}_{L^2(M)}.
\end{aligned}
\end{equation}
Strict positivity is a condition on the self-adjoint operator \(A\), not pointwise positivity of \(V\). Unless otherwise stated, \(b\geq0\), \(b\not\equiv0\). Input, output, and time units are calibrated. Only \(f\) varies between experiments.

On each finite horizon \(L>0\), write \(Y_{a,L}\) for the restriction of the response to \([0,L]\). It is a smooth germ from \(L^1(0,L;\R)\) to \(C([0,L];\R)\) at zero input; Appendix~\ref{app:analytic-bridge} gives the Sobolev construction. For a signed \(a\), the small neighborhood may depend on \(L\); no large-data or global-in-time existence assertion is required. We use raw Fr\'echet derivatives: the coefficient of \(\varepsilon^n\) in \(Y_a(\varepsilon f)\) is \(D^nY_a(0)[f,\ldots,f]/n!\). The input-output map is odd, so even amplitude derivatives vanish.

For the geometric comparison, assume that \(A\) has simple spectrum and that \(b\) is \emph{cyclic}: \(\ip{b}{\phi_k}\ne0\) for every normalized eigenfunction \(\phi_k\). Assume also \(ab\not\equiv0\). Neither an integral normalization of \(b\) nor prior knowledge of \(V\) or \(a\) is imposed.

\begin{theorem}[Geometric determination]\label{thm:geometry}
Consider two systems \eqref{eq:model} satisfying these assumptions. Suppose their first and seventh response derivatives agree on all smooth temporal directions on every finite horizon. Then there is a Riemannian isometry
\(\Phi:M_2\to M_1\) such that
\begin{equation}\label{eq:geometry-conclusion}
\begin{aligned}
V_2&=V_1\circ\Phi,\qquad b_2=b_1\circ\Phi
&&\text{on }M_2,\\
a_2&=a_1\circ\Phi
&&\text{on }\overline{\{b_2>0\}}.
\end{aligned}
\end{equation}
\end{theorem}

The data consist of two entire multilinear response functionals. Seventh order is a sufficient amplitude order in this construction; it is not seven measurements and is not proved minimal. The proof uses arbitrarily long finite prefixes and twelve one-sided interval-length derivatives. It gives no finite-experiment or fixed-horizon reconstruction procedure.

\begin{theorem}[Ordered coefficients from the seventh derivative]\label{thm:ordered}
Fix \(M,g,A,b\) as in \eqref{eq:model}, with \(b\geq0\) nonzero. Let \(a_1,a_2\) be smooth real coefficients with \(a_1\leq a_2\) pointwise. If their seventh response derivatives agree for all temporal directions and all finite horizons, then \(a_1=a_2\) on \(M\). The same holds with the order reversed.
\end{theorem}

This fixed-geometry theorem does not require simple spectrum, cyclicity, or nonzero overlap \(ab\). When it is applied after Theorem~\ref{thm:geometry}, those assumptions are still needed for the preceding geometric identification. Pointwise comparability is an additional hypothesis; it is not inferred from response equality. The result is formulated for the specified seventh-derivative data and makes no claim that this amplitude order is necessary for ordered recovery from a richer response data set.

\begin{table*}[t]
\centering\small
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{0.16\textwidth}>{\raggedright\arraybackslash}p{0.22\textwidth}>{\raggedright\arraybackslash}p{0.26\textwidth}>{\raggedright\arraybackslash}X@{}}
\toprule
Question & Unknown and fixed quantities & Data and main assumptions & Conclusion and limit\\
\midrule
Geometric determination & Unknown \(g,V,b,a\) on a closed connected manifold & Exact \(DY(0),D^7Y(0)\), all directions and horizons; simple spectrum, nonnegative cyclic \(b\), \(ab\not\equiv0\) & Global \(g,V,b\) up to isometry; \(a\) on \(\overline{\{b>0\}}\). No stability estimate or general hidden-coefficient uniqueness.\\
\addlinespace
Ordered coefficient determination & Unknown ordered pair \(a_1,a_2\); fixed \(g,A,b\) & Exact \(D^7Y(0)\), all directions and horizons; \(b\geq0\), \(b\not\equiv0\) & Global equality of \(a\). No spectral simplicity, cyclicity, or nonzero overlap is needed for this fixed-geometry statement.\\
\addlinespace
Coefficient instability & Unknown unordered oscillatory \(a_{N,\pm}\); fixed \(g,A,b\) & Entire response on one small \(L^1(0,T)\) ball; scalar \(C[0,T]\) norm; fixed Gevrey envelopes & Stretched-exponentially small data gap at each fixed \(T\); no uniform H\"older coefficient estimate. This is not a geometric-instability theorem.\\
\bottomrule
\end{tabularx}
\caption{Three inverse questions for the same fixed-port equation. Exact derivative information over all horizons and a noisy full response on a fixed input ball have different quantifiers. The instability pairs have sign-changing differences and are outside the ordered class.}\label{tab:scope}
\end{table*}

\subsection{Why calibration is part of the experiment}
If instead the drive and receiver have unknown gains \(\gamma,\eta>0\), the observed map is
\begin{equation}\label{eq:gain}
y(f)=\gamma\eta\,Y_{\gamma^2a}(f).
\end{equation}
Indeed, write \(q=\gamma z\) in the equation with source \(\gamma bf\). The transformation
\((a,\gamma,\eta)\mapsto(a/c^2,c\gamma,\eta/c)\), \(c>0\), leaves the full output unchanged. Calibration removes this particular ambiguity; it is not an inference from the number of response derivatives. This direct substitution will also distinguish the calibrated instability result from gain nonidentifiability.

\section{A quartic accessible at order seven}\label{sec:quartic}
The proof first identifies the linear waves, then extracts their spatial products. Its target is
\(\int a^3b^4v^4\) for a linearized configuration \(v\), not a nonlinear-state conjugacy. Figure~\ref{fig:extraction} records which data supply each step.

\begin{figure*}[t]
\centering\includegraphics[width=0.94\textwidth]{extraction_mechanism.pdf}
\caption{Exact-data mechanism. The four prefix and three continuation amplitude directions use the raw seventh derivative; the twelve interval-length derivatives are a separate operation. The first response supplies the spectral unitary and dense linearized configurations. The lower row shows the subsequent geometric deductions and their essential inputs. The generated observables and the interior test sources used after local identification are mathematical constructions, not additional physical actuators.}\label{fig:extraction}
\end{figure*}

\subsection{The linear spectral comparison}
Choose real eigenfunctions with
\(A_j\phi_{j,k}=\omega_{j,k}^2\phi_{j,k}\) and
\(\beta_{j,k}=\ip{b_j}{\phi_{j,k}}>0\).
The first response has kernel
\begin{equation}\label{eq:linear}
k_j(t)=\sum_k\beta_{j,k}^2
\frac{\sin(\omega_{j,k}t)}{\omega_{j,k}}.
\end{equation}
Its Laplace transform is
\(\sum_k\beta_{j,k}^2/(s^2+\omega_{j,k}^2)\).
Uniqueness of the Stieltjes transform, simplicity, and cyclicity identify all eigenvalues and residues. Write the matched frequencies as \(\omega_k\). Equality of the first responses therefore defines a real unitary
\begin{equation}\label{eq:U}
U\phi_{1,k}=\phi_{2,k},\quad UA_1=A_2U,\quad Ub_1=b_2.
\end{equation}
Elliptic spectral Sobolev norms show that \(U\) and \(U^{-1}\) preserve smooth functions and every fixed Sobolev order. They are not at this point known to preserve products or nonlinear trajectories.

\subsection{Why isolate a pure state quartic?}
The ordinary cubic response is already informative. With
\(S(t)=A^{-1/2}\sin(t\sqrt A)\) and
\(v_f(t)=\int_0^tS(t-s)b f(s)\dd s\), Duhamel differentiation gives
\begin{equation}\label{eq:third-response}
\begin{aligned}
&D^3Y_a(0)[f_1,f_2,f_3](t)\\
&\quad=-6\int_0^t
\ip{S(t-s)b}{a\,v_{f_1}(s)v_{f_2}(s)v_{f_3}(s)}\dd s .
\end{aligned}
\end{equation}
This is a causal time integral; its receiver factor is tied to the same propagation history. It is not directly a freely polarized spatial quartic. We seek an observation whose fourth preparation derivative isolates a quartic at one endpoint. A residual state-quadratic term would also involve higher variations of the nonlinear prefix. The cancellation below removes precisely those terms. This motivates the construction without claiming that third or fifth response data could never suffice.

\subsection{A universal Hamiltonian cancellation}
Work in one system and suppress the volume measure in integrals. On smooth phase variables \((q,p)\), set
\begin{equation}\label{eq:H}
\begin{gathered}H=\tfrac12\ip p p+\tfrac12\ip q{Aq}+\tfrac14\int a q^4,\\
h_c=\ip c q,\qquad h=h_b.\end{gathered}
\end{equation}
Our bracket is \(\PB FG=\int(F_qG_p-F_pG_q)\), so a constant input \(\alpha\) gives Hamiltonian \(H-\alpha h\). Define
\begin{equation}\label{eq:building}
\begin{aligned}
p_c&=\PB{h_c}H,& R_c&=-\PB{p_c}H,\\
K_{cd}&=\PB{p_c}{\PB{p_d}H},&
S_{cd}&=\PB{R_c}{\PB{R_d}H}.
\end{aligned}
\end{equation}
Direct differentiation gives
\begin{equation}\label{eq:building-eval}
\begin{aligned}
R_c&=\ip{Ac}q+\int acq^3,\\
K_{cd}&=\ip c{Ad}+3\int acdq^2,\\
S_{cd}&=\int(Ac+3acq^2)(Ad+3adq^2).
\end{aligned}
\end{equation}
Starting with \(h\) alone, the same bracket formulas generate
\begin{equation}\label{eq:generated}
\begin{aligned}
h_d&=-\tfrac16\PB{p_b}{K_{bb}},&d&=ab^3,\\
\mathcal D&=\tfrac16\PB{K_{bb}}H=\int ab^2qp,\\
h_c&=\PB{R_b}{\mathcal D}-3R_d,&
c&=ab^2Ab-3A(ab^3).
\end{aligned}
\end{equation}
In the last line, the cubic terms cancel. Generated profiles are observables represented by universal brackets, not added physical actuators.

\begin{lemma}[Signed quartic identity]\label{lem:quartic}
With the definitions above,
\begin{equation}\label{eq:W}
\begin{aligned}
\mathcal W&=\tfrac19
\bigl(\PB{S_{bb}}{\mathcal D}-3S_{b,d}-K_{b,c}\bigr)\\
&=\int a^3b^4q^4-\tfrac19\int ab^2(Ab)^2.
\end{aligned}
\end{equation}
\end{lemma}
\begin{proof}
The first term in the numerator has quadratic part
\(12\int a^2b^3(Ab)q^2\) and quartic part
\(36\int a^3b^4q^4\).
The corresponding parts of \(3S_{b,d}\) are
\(9\int[a^2b^3Ab+abA(ab^3)]q^2\) and
\(27\int a^3b^4q^4\).
The quadratic part of \(K_{b,c}\) is
\(3\int[a^2b^3Ab-3abA(ab^3)]q^2\).
Thus all quadratic terms cancel. Self-adjointness reduces the constant numerator to
\[
\begin{aligned}&-3\ip{Ab}{A(ab^3)}\\
&\quad-\ip{Ab}{ab^2Ab-3A(ab^3)}=-\int ab^2(Ab)^2.\end{aligned}
\]
Division by nine proves the identity.
\end{proof}
The state-independent offset in \eqref{eq:W} is generally nonzero. The algebra uses self-adjointness, not a differential product rule for \(A\), and also holds for symmetric finite matrices with componentwise cubic force. The geometric conclusions still require a Laplace-type operator; arbitrary nonlocal quartic interactions do not satisfy the displayed identity.

\subsection{The measured seventh-order extraction}\label{sec:chronology}
The Lie polynomial \(\mathcal W\) has nine occurrences of \(H\) and four of \(h\). The exact certificate in Appendix~\ref{app:certificate} expresses it as
\begin{equation}\label{eq:rooted}
\mathcal W=\sum_w c_w
[X_1,[X_2,\ldots,[X_{12},h]\ldots]],
\end{equation}
where each \(X_i\) is \(H\) or \(h\), and
\(I(w):=\{i:X_i=h\}\) contains three positions. The terminal \(h\) is the measured output.

Fix a prefix direction \(f\) on \([0,L]\). Append twelve constant-input intervals of lengths \(\tau_i>0\), and put
\[
T_\tau=L+\sum_{i=1}^{12}\tau_i,\qquad
s_i=L+\sum_{j<i}\tau_j,\qquad
e_i^\tau=\boldsymbol 1_{[s_i,s_i+\tau_i]} .
\]
Let \(\widehat f\) be \(f\) extended by zero to \([0,T_\tau]\). For
\(I(w)=\{i_1,i_2,i_3\}\), the measured scalar is
\begin{equation}\label{eq:measured-functional}
\begin{aligned}
\mathscr R_w(\tau;f)
&=D^7Y_{a,T_\tau}(0)\\[-0.3ex]
&\quad[\widehat f,\widehat f,\widehat f,\widehat f,
e_{i_1}^\tau,e_{i_2}^\tau,e_{i_3}^\tau](T_\tau).
\end{aligned}
\end{equation}
The derivative is raw: no \(7!\) is divided out in this mixed-direction evaluation.

\begin{proposition}[Observable endpoint quartic]\label{prop:extraction}
For the smooth system \eqref{eq:model}, the one-sided mixed length derivatives below exist and satisfy
\begin{equation}\label{eq:measured-quartic}
\begin{aligned}
&-\frac1{24}\sum_w c_w
\left.\partial_{\tau_1}\cdots\partial_{\tau_{12}}
\mathscr R_w(\tau;f)\right|_{\tau=0^+}\\
&\hspace{3em}=\int_M a^3b^4v_f(L)^4\dd V .
\end{aligned}
\end{equation}
Thus exact seventh-derivative data determine this quartic on every linearized prefix endpoint.
\end{proposition}
\begin{proof}
Let \(z_{\varepsilon f}(L)\) be the actual nonlinear prefix state and let \(F(\varepsilon,\alpha,\tau)\) be its output after the twelve continuations with amplitudes \(\alpha_i\). At fixed positive lengths,
\(\mathscr R_w=\left.\partial_\varepsilon^4
\prod_{i\in I(w)}\partial_{\alpha_i}F\right|_{\varepsilon=\alpha=0}\).
Hamiltonian differentiation acts as \(G\mapsto\{G,H-\alpha_i h\}\).
Twelve right-adjoint signs cancel, and the three input terms \(-h\) contribute a minus sign. Consequently
\begin{equation}\label{eq:chronological}
\begin{aligned}
&\left.\partial_\varepsilon^4
\mathcal W(z_{\varepsilon f}(L))\right|_0\\
&\quad=-\sum_w c_w
\left.\partial_{\tau_1}\cdots\partial_{\tau_{12}}
\mathscr R_w(\tau;f)\right|_{0^+}.
\end{aligned}
\end{equation}
Since \(q_{\varepsilon f}(L)=\varepsilon v_f(L)+O(\varepsilon^3)\), the exact quartic-plus-constant identity \eqref{eq:W} gives
\begin{equation}\label{eq:prefix}
\frac1{24}\left.\partial_\varepsilon^4
\mathcal W(z_{\varepsilon f}(L))\right|_0
=\int a^3b^4v_f(L)^4.
\end{equation}
The offset disappears here, after differentiation. There are no quadratic terms to introduce higher prefix variations.

For completeness, the analytic order of operations is essential. On
\(E_s=H^{s+1}(M)\times H^s(M)\), \(s>d/2\), the differentiated mild equation gives, for each fixed order and horizon,
\begin{equation}\label{eq:Ln}
\norm{D^nz_0[f_1,\ldots,f_n]}_{CE_s}
\le C_{n,L,s}\prod_i\norm{f_i}_{L^1}.
\end{equation}
First extend the amplitude functional to the fixed steps in
\eqref{eq:measured-functional} using this bound. Then differentiate its finite flow composition in the interval lengths on a sufficiently high Sobolev scale and take the one-sided boundary value. The vector field maps \(E_{s+1}\) smoothly into \(E_s\); a finite derivative reserve suffices because only twelve length differentiations occur. Appendix~\ref{app:analytic-bridge} supplies the details. No moving-indicator derivative in \(L^1\), infinite Lie series, or negative-time experiment enters.
\end{proof}

\subsection{From prefix configurations to all smooth functions}
The unitary \eqref{eq:U} gives \(Uv_{1,f}=v_{2,f}\). This linear relation, rather than a nonlinear trajectory conjugacy, is all that the extraction needs. The union of the first configurations over finite horizons is dense in every fixed Sobolev norm: for an eigenmode \(\ell\), the realizable average
\begin{equation}\label{eq:density}
\frac{2\omega_\ell}{L\beta_\ell}
\int_0^L\sin(\omega_\ell t)S(t)b\dd t
\longrightarrow\phi_\ell
\end{equation}
converges by spectral orthogonality and dominated convergence. Smoothness of \(b\) supplies summable domination in every fixed spectral Sobolev norm. Prefixes can be shifted to a common horizon, so finite sums are accessible as well. Appendix~\ref{app:analytic-bridge} proves these assertions. Small \(\beta_\ell\) can require large direction norms; the amplitude limit is taken first, and no uniform control cost is claimed.

Combining the extraction with this density gives
\begin{equation}\label{eq:quartic-equality}
\int_{M_1}w_1u^4\dd V_1
=\int_{M_2}w_2(Uu)^4\dd V_2,\qquad w_j=a_j^3b_j^4,
\end{equation}
for every real smooth \(u\). These are signed quartic forms, not \(L^4\) norms.

\section{From the quartic to geometry}\label{sec:geometry}
\subsection{Ground-state calibration}
Let \(\psi_j>0\) be the \(L^2\)-normalized ground state of \(A_j\). Nonnegativity of the port fixes its sign in \eqref{eq:U}, hence \(U\psi_1=\psi_2\). Introduce
\begin{equation}\label{eq:ground}
\begin{aligned}
\dd\mu_j&=\psi_j^2\dd V_j,\\
\mathcal U f&=\psi_2^{-1}U(\psi_1 f),\\
\mathcal L_jf&=\psi_j^{-1}A_j(\psi_j f)\\
&=-\Delta_{g_j}f-2\nabla\log\psi_j\cdot\nabla f+\lambda_0 f.
\end{aligned}
\end{equation}
The map \(\mathcal U:L^2(\mu_1)\to L^2(\mu_2)\) is unitary,
\(\mathcal U1=1\), and
\(\mathcal U\mathcal L_1=\mathcal L_2\mathcal U\).
It would generally be incorrect to set \(U1=1\) for an unknown potential. Positive-ground-state methods in inverse spectral problems are discussed, for example, by Lu~\cite[Section~2, Lemma~2.1]{Lu}.

Set \(\zeta_j=w_j\psi_j^2\). Equation~\eqref{eq:quartic-equality} becomes
\[
\int\zeta_1 f^4\dd\mu_1
=\int\zeta_2(\mathcal U f)^4\dd\mu_2.
\]
Real polarization, with two slots equal to \(1\), yields
\(\mathcal U M_{\zeta_1}=M_{\zeta_2}\mathcal U\), where \(M_\zeta\) denotes multiplication. With one slot equal to \(1\), it yields
\[
\mathcal U(\zeta_1fg)=\zeta_2(\mathcal U f)(\mathcal U g).
\]
Consequently
\begin{equation}\label{eq:product}
\zeta_2\bigl[\mathcal U(fg)-(\mathcal U f)(\mathcal U g)\bigr]=0.
\end{equation}
No sign condition on \(\zeta_j\) was needed.

\subsection{A marked local isometry}
Write \(E_j=\{\zeta_j\ne0\}=\{a_jb_j\ne0\}\). At each \(x\in E_2\), evaluation of \(\mathcal U f\) at \(x\) is a real unital character of \(C^\infty(M_1)\). It is evaluation at a point \(\tau(x)\): multiplicativity and smooth square roots of \(c\pm f\), \(c>\norm f_\infty\), first bound the character in the uniform norm; its extension to \(C(M_1)\) is a point evaluation. Moreover, \(\mathcal U\zeta_1=\zeta_2\) gives
\[
\zeta_1(\tau(x))=\zeta_2(x)\ne0,
\]
so the evaluation point lies in \(E_1\). The construction for \(\mathcal U^{-1}\) is its inverse. Smooth coordinate cutoffs then give a smooth diffeomorphism
\(\tau:E_2\to E_1\).

The multiplication intertwining also carries the nonzero spectral projections of \(M_{\zeta_j}\). Thus \(\mathcal U\) maps the supported \(L^2\) spaces of \(E_1,E_2\) onto each other. Its local pullback representation implies \(\tau^*\mu_1=\mu_2\). Comparing principal symbols in \eqref{eq:ground}, for smooth functions \(f_1,f_2\), gives
\[
\begin{aligned}
&g_2^{-1}\bigl(d(f_1\circ\tau),d(f_2\circ\tau)\bigr)\\
&\qquad=\bigl[g_1^{-1}(df_1,df_2)\bigr]\circ\tau .
\end{aligned}
\]
Thus \(\tau^*g_1=g_2\). Riemannian volume is now preserved as well, so positivity gives \(\psi_2=\psi_1\circ\tau\). Hence
\begin{equation}\label{eq:localU}
Uu=u\circ\tau\quad\hbox{on }E_2.
\end{equation}
Both metric and weighted-measure information are needed to remove the ground-state multiplier. Function-space intertwiners as a route to geometry have a substantial precedent~\cite{Arendt}; \eqref{eq:product} is the structure supplied by the response in this setting.

\subsection{Global completion with the marking preserved}
Choose a nonempty patch \(O_2\Subset E_2\) and let \(O_1=\tau(O_2)\). For matched small balls \(B_1\subset O_1\) and \(B_2=\tau^{-1}(B_1)\), local pullback, volume preservation, and global unitarity give
\[
U L^2(B_1)=L^2(B_2).
\]
Intertwining the wave equation and using interior approximate configuration controllability then gives the same equality for the domains
\(\{x:\dist(x,B_j)<t\}\).
The relevant classical mechanism is finite propagation, interior unique continuation~\cite[Theorem~3.24]{LaurentLeautaudUC}, and duality~\cite{KOP,Helin}. The smooth scalar potential is included; these are virtual test sources in the proof, not additional measured actuators.

It follows that \(\mathcal U\) intertwines multiplication by distance-to-point functions whose centers lie in the matched patches. These functions separate all points. The algebra they generate is uniformly dense in \(C(M_j)\), so the intertwiner extends to a unital algebra isomorphism on continuous functions. Its smoothness and operator intertwining yield a global isometry \(\Phi:M_2\to M_1\) extending \(\tau|_{O_2}\). Appendix~\ref{app:marked} details this established geometric completion, including the support and marking arguments.

Unitarity removes the ground-state multiplier globally, giving \(Uu=u\circ\Phi\). Applying \(UA_1=A_2U\) to \(1\) yields \(V_2=V_1\circ\Phi\), and \(Ub_1=b_2\) gives the port equality. Equation~\eqref{eq:quartic-equality} then identifies
\[
a_2^3b_2^4=(a_1^3b_1^4)\circ\Phi.
\]
On \(\{b_2>0\}\), cancellation and injectivity of the real cube give the coefficient equality; continuity extends it to the closure. This proves Theorem~\ref{thm:geometry}.

\section{Information beyond the support of the port}\label{sec:ordered}
The quartic \eqref{eq:quartic-equality} vanishes where \(b=0\), but it uses only part of the seventh response. At fixed geometry, that same response order also yields a strictly monotone scalar on ordered coefficient families. The issue is positivity for arbitrary signed backgrounds from \(D^7Y(0)\) alone; no third- or fifth-derivative data are assumed.

\subsection{The two seventh-order interaction patterns}
Define the time-integrated Green operator by
\((KF)(t)=\int_0^t S(t-s)F(s)\dd s\). In this subsection \(q_n\) denotes the coefficient of \(\varepsilon^n\), so \(D^nq(0)[f,\ldots,f]=n!q_n\). Write
\[
u=K(bf),\quad w=K(au^3),\quad z=K(au^2w).
\]
The coefficient hierarchy for \(q_{\varepsilon f}\) gives
\begin{equation}\label{eq:q7}
\begin{gathered}q_1=u,\quad q_3=-w,\quad q_5=3z,\\
q_7=-9K(au^2z)-3K(auw^2).\end{gathered}
\end{equation}
The chain and fork terms have weights nine and three. Together they account for the twelve ordered ternary trees with seven leaves. A raw mixed derivative additionally labels the leaves in all \(7!\) orders. These are standard Volterra and differentiation constructions~\cite{Rugh}, with the normalization important for the results below.

\subsection{An observable elliptic scalar}
Take \(f_{\sigma,L}(t)=e^{\sigma(t-L)}\) on \([0,L]\), \(\sigma>0\), and define
\[
J_{\sigma,L}(a)=\frac1{7!}
D^7Y_a(0)[f_{\sigma,L},\ldots,f_{\sigma,L}](L).
\]
Growing-exponential probing is classical~\cite{Rugh}. Here the order of limits is first the amplitude derivative, then \(L\to\infty\) at fixed \(\sigma\), and finally \(\sigma\downarrow0\).
With \(R=A^{-1}\) and \(u=Rb>0\), the resulting scalar is
\begin{equation}\label{eq:P}
\begin{aligned}
J_0(a)&=-12P(a),\\
P(a)&=\int_M a u^2 v^2\dd V,\qquad v=R(au^3).
\end{aligned}
\end{equation}
Appendix~\ref{app:ordered} justifies both limits using \eqref{eq:q7} and resolvents \((A+k^2\sigma^2)^{-1}\). No relaxation of an undamped wave, or extra elliptic measurement, is assumed.

\begin{lemma}[Positive signed sensitivity]\label{lem:positive}
For real smooth \(a,h\),
\begin{equation}\label{eq:G}
\begin{aligned}
DP(a)[h]&=\int hG_a,\qquad z=v/u,\\
G_a&=2u^2v^2\\
&\quad+u^3R\bigl(bz^2+2u|\nabla z|_g^2\bigr).
\end{aligned}
\end{equation}
Thus \(G_a\geq0\), and \(G_a>0\) everywhere if \(a\not\equiv0\).
\end{lemma}
\begin{proof}
Differentiation of \eqref{eq:P} and self-adjointness give
\(G_a=u^2v^2+2u^3R(au^2v)\).
The product rule
\[
A(uz^2)=2zA(uz)-z^2Au-2u|\nabla z|_g^2
\]
and \(Av=au^3\), \(Au=b\), give \eqref{eq:G}. The resolvent of a strictly positive scalar Schr\"odinger operator on a connected compact manifold is positivity improving; a positive-ground-state maximum principle proves this even when \(V\) changes sign. If the nonnegative bracket in \eqref{eq:G} vanished identically, then \(z\) would be constant and \(bz^2=0\), forcing \(z=0\) and then \(a=0\).
\end{proof}

Signed-coefficient monotonicity has precedents in semilinear inverse problems with richer spatial data~\cite{Lin}. The particular identity \eqref{eq:G} establishes the sign for this cubic-in-\(a\) scalar. Positivity of \(a\) itself is not assumed.

For \(h\geq0\), \(h\not\equiv0\), cubic homogeneity gives the exact midpoint identity
\begin{equation}\label{eq:midpoint}
\begin{aligned}
P(a+h)-P(a)&=DP(a+h/2)[h]+\tfrac14P(h)\\
&\geq\tfrac14P(h)>0.
\end{aligned}
\end{equation}
Equality in the first inequality is attained at \(a=-h/2\), so \(1/4\) is sharp in this signed class. Equality of the seventh responses implies equality of \(J_0\), and hence of \(P\); \eqref{eq:midpoint} proves Theorem~\ref{thm:ordered}.

The same argument gives a fixed-operator cubic gap in \(\norm h_{L^1}\). A specified shared nonzero visible coefficient patch improves that gap to a linear one. The associated finite-horizon estimates require horizons growing as derivative-data error decreases; the precise conditional bounds are in Appendix~\ref{app:ordered}. They provide no fixed-time H\"older stability for unordered coefficients.

The scalar \(P\) itself is not complete for sign-changing perturbations. With two disjoint nonnegative hidden bumps \(\chi_1,\chi_2\) and \(a_0\not\equiv0\), the implicit function theorem and \(DP(a_0)[\chi_2]>0\) give distinct coefficients
\(a_0+t\chi_1+s(t)\chi_2\) with the same \(P\), where \(s'(0)<0\). This is equal data for the compressed scalar only. It is not an equal-data example for the full seventh response.

\section{Severe instability of the full response}\label{sec:instability}
We now fix a flat torus
\(M=\T^d=(\R/2\pi\Z)^d\), \(d=2,3\), with normalized volume, and a known operator
\[
A=\mu-\Delta+V>0,\qquad \mu>0.
\]
The potential and nonnegative port are fixed and calibrated. The unknown is only the cubic coefficient. Fix a finite horizon \(T>0\) and define the data distance
\begin{equation}\label{eq:data-distance}
d_{T,r}(a,\widetilde a)=
\sup_{\norm f_{L^1(0,T)}\leq r}
\norm{Y_a(f)-Y_{\widetilde a}(f)}_{C[0,T]},
\end{equation}
whenever a common response ball is defined. The supremum is over real controls. Temporal derivatives of the output are not part of this norm.

For an even, radially nondecreasing, submultiplicative weight \(\omega:\Z^d\to[1,\infty)\), \(\omega(0)=1\), let
\begin{equation}\label{eq:Wnorm}
\W_\omega=\left\{u:\norm u_\omega
=\sum_{k\in\Z^d}\omega(k)|\widehat u(k)|<\infty\right\}.
\end{equation}
This is a Banach algebra. We use either
\(\omega_p(k)=(1+|k|)^p\), \(p\geq0\), or
\(\omega_{\tau,\alpha}(k)=e^{\tau|k|^\alpha}\), with \(\tau>0\) and \(0<\alpha<1\).
We write \(\W_0\) for the unweighted algebra \(\omega\equiv1\) and \(\W_{\tau,\alpha}=\W_{\omega_{\tau,\alpha}}\).
The latter permits nonzero smooth functions supported in a proper stripe; the analytic endpoint \(\alpha=1\) would not. The corresponding Gevrey/Fourier facts are classical~\cite{KRS}.

Choose real \(V,b,a_0,\chi\in\W_\omega\), and set
\begin{equation}\label{eq:pair}
\begin{gathered}a_{N,\pm}=a_0\pm\rho_N\chi(x)\cos(Nx_2),\\
N\in\{1,2,\ldots\},\quad 0\leq\rho_N\leq\rho_*.\end{gathered}
\end{equation}
For hidden perturbations, require \(\supp\chi\subset\{b=0\}\).
Write
\begin{equation}\label{eq:constants}
\begin{aligned}
B&=\norm b_\omega,\quad A_0=\norm{a_0}_\omega,\quad X=\norm\chi_\omega,\\
M_\omega(T)&=\mu^{-1/2}
\exp\bigl(T\mu^{-1/2}\norm V_\omega\bigr).
\end{aligned}
\end{equation}

Only the fixed envelopes \(V,b,a_0,\chi\) have controlled \(\W_\omega\) norms. The oscillatory coefficients \(a_{N,\pm}\) generally do \emph{not} have a uniform Gevrey norm as \(N\) grows. The proof retains the carrier as a separate integer index so that the lifted coefficient has a uniform norm. This is why the nonlinear input ball below is independent of \(N\); Section~\ref{sec:minimax} later places the physical coefficients in one bounded Sobolev class.

\begin{theorem}[Full nonlinear suppression]\label{thm:instability}
Choose \(r>0\), put \(R_*=2M_\omega(T)Br\), and assume
\begin{equation}\label{eq:kappa}
\kappa=3TM_\omega(T)(A_0+\rho_*X)R_*^2\leq\tfrac12.
\end{equation}
Then the same input ball defines the responses of every pair \eqref{eq:pair}, and
\begin{equation}\label{eq:full-bound}
d_{T,r}(a_{N,+},a_{N,-})
\leq
\frac{32T M_\omega(T)^4B^4X\,\rho_N r^3}{\omega(Ne_2)}.
\end{equation}
For \(\omega=\omega_{\tau,\alpha}\), all constants and the radius are independent of \(N\), and the right side is
\(C_T\rho_Nr^3e^{-\tau N^\alpha}\).
The class includes fixed \(A,b,\chi\) with simple spectrum, nonnegative cyclic \(b\), and a nonempty open hidden stripe.
\end{theorem}

The estimate holds for every prescribed, arbitrarily large but finite \(T\), with its own constants and small radius. It is an upper bound on the data gap; it does not assert that the gap is nonzero, prove hidden-coefficient injectivity, or produce exact nonuniqueness. In particular, the result is not only a short-time failure to reach the hidden stripe. There is no estimate uniform over unbounded horizons.

\subsection{Uniform bounds after modulation}
Let \(M_{j,N}u=e^{ijNx_2}u\) and
\(S_{j,N}(t)=M_{j,N}^{-1}S(t)M_{j,N}\).
For the free operator \(\mu-\Delta\), this is the Fourier multiplier
\[
\frac{\sin\bigl(t\sqrt{\mu+|k+jNe_2|^2}\bigr)}
{\sqrt{\mu+|k+jNe_2|^2}},
\]
whose norm on \(\W_\omega\) is at most \(\mu^{-1/2}\), uniformly in \(j,N,t\).
Multiplication by \(V\) commutes with modulation and has norm at most \(\norm V_\omega\). The Duhamel equation
\[
S_{j,N}=S^0_{j,N}
-\int_0^t S^0_{j,N}(t-s)V S_{j,N}(s)\dd s
\]
and Gronwall yield
\begin{equation}\label{eq:mod-bound}
\sup_{0\leq t\leq T}\norm{S_{j,N}(t)}_{\W_\omega\to\W_\omega}
\leq M_\omega(T).
\end{equation}
Dominated convergence and the uniformly convergent Volterra series prove strong continuity. The series agrees with the usual \(L^2\) Green solution on smooth functions. This is a bound on the sine Green kernel, for which \(S(0)=0\), not an exponential of a bounded Laplacian.

\subsection{Odd modulation indices in the full solution}
To control all nonlinear orders on one input ball, attach an auxiliary integer index \(j\) to the carrier \(e^{ijNx_2}\). This modulation index is not a physical charge. Work in
\[
\begin{gathered}
\cZ_\omega=\ell^1(\Z;\W_\omega),\qquad
\norm Q_{\cZ_\omega}=\sum_j\norm{Q_j}_\omega,\\
(Q*P)_j=\sum_\ell Q_\ell P_{j-\ell}.
\end{gathered}
\]
The map
\(\Pi_N Q=\sum_j e^{ijNx_2}Q_j\)
is bounded into the unweighted Wiener algebra \(\W_0\), is multiplicative, and intertwines the diagonal family
\((S_{j,N}(t))_j\) with the physical Green kernel. It need not be injective.

Lift the source to charge zero and the plus coefficient to
\[
\mathfrak a_0=a_0,\qquad
\mathfrak a_{1}=\mathfrak a_{-1}=\rho_N\chi/2.
\]
Its norm is at most \(A_0+\rho_*X\); for the minus model, reverse the two off-zero signs. Let \(\mathcal S_N(t)\) act diagonally by \(S_{j,N}(t)\), and define \((Jf)_0(t)=\int_0^tS(t-s)b f(s)\dd s\) and \((Jf)_j=0\) for \(j\ne0\). The lifted mild equation on \(C([0,T];\cZ_\omega)\) is
\[
Q=Jf-\int_0^t\mathcal S_N(t-s)(\mathfrak a*Q*Q*Q)(s)\dd s.
\]
Condition \eqref{eq:kappa} makes this a contraction on the radius-\(R_*\) ball. Its source has norm at most \(R_*/2\), and its cubic term at most \(\kappa R_*/3\). Thus the same ball and contraction constant work for every \(N\).

The parity map \((\mathcal P Q)_j=(-1)^jQ_j\) is an algebra automorphism, commutes with propagation, fixes the source, and maps the plus coefficient to the minus coefficient. Uniqueness therefore gives
\[
Q_-=\mathcal P Q_+.
\]
Their difference contains only odd nonzero charges, even after arbitrarily many nonlinear interactions. This cancellation is why the comparison uses opposite perturbations: comparing only \(a_0+h_N\) with \(a_0\) leaves even interactions that may return to charge zero.

Subtracting the fixed-point equations gives
\[
\norm{Q_+-Q_-}_{C\cZ_\omega}
\leq\frac{2TM_\omega(T)\rho_NX R_*^3}{1-\kappa}.
\]
For \(j\ne0\), Fourier coefficient extraction implies
\[
\left|\int b\,e^{ijNx_2}u\right|
\leq\frac{B\norm u_\omega}{\omega(jNe_2)}
\leq\frac{B\norm u_\omega}{\omega(Ne_2)}.
\]
Apply this to each odd charge and sum. Using \(1-\kappa\geq1/2\) and \(R_*=2M_\omega(T)Br\) proves \eqref{eq:full-bound}.

The uniform bound \eqref{eq:mod-bound}, followed by truncation of the \(\ell^1\) tails, proves strong continuity of the diagonal family on \(\cZ_\omega\). The bounded map \(\Pi_N:\cZ_\omega\to\W_0\) commutes with the Bochner integral. Its multiplicativity and propagation intertwining turn the lifted equation into the physical mild equation; injectivity of \(\Pi_N\) is unnecessary. Local uniqueness in \(C([0,T];\W_0)\) identifies this solution with the measured response, and conjugation symmetry makes it real for real inputs and coefficients. For each fixed \(N\), smooth spatial data and controls give the classical wave solution by tame Sobolev estimates using the already bounded \(C^0\) norm. These higher-norm bounds may depend on \(N\); \eqref{eq:full-bound} does not use them. General \(L^1\) controls give the mild solution on the same ball. Figure~\ref{fig:carrier-parity} summarizes the cancellation that makes the bound uniform.

\begin{figure}[tb]
\centering\includegraphics[width=\columnwidth]{carrier_parity.pdf}
\caption{Mechanism of the full-response estimate. An interaction with the baseline coefficient has index \(0\), while an oscillatory coefficient factor contributes \(+1\) or \(-1\). The plus/minus difference removes every even number of oscillatory factors. The remaining total index is odd and nonzero, so receiver pairing gains \(\omega(Ne_2)^{-1}\). This is a schematic of the exact parity identity, not a numerical decay plot or a truncation of the nonlinear solution.}\label{fig:carrier-parity}
\end{figure}

\subsection{Cyclicity and the hidden support condition}
The conditions in Theorem~\ref{thm:instability} do not require a symmetric or noncyclic example. In a fixed real \(\W_{\tau,\alpha}\) potential ball with \(\norm V_\infty<\mu/2\), finite eigenclusters can be split by arbitrarily small trigonometric-polynomial perturbations. Baire category then gives simple spectrum. This follows the classical generic-simplicity principle~\cite{Albert}, with the finite splitting argument supplied in Appendix~\ref{app:generic}.

For such a potential, fix a closed stripe with nonempty interior and open complement. In the complete cone of nonnegative \(\W_{\tau,\alpha}\) ports supported in the stripe, each condition \(\ip b{\phi_k}\ne0\) is open and dense: unique continuation allows a nonnegative Gevrey bump where \(\phi_k\) has one sign. A second Baire argument gives one cyclic port. Choose nonzero \(\chi(x_1)\) in the complementary stripe and normalize \(b\), if desired, by \(\int b=1\).

Any isometry preserving this fixed \(A,b\) acts by a sign on each real simple eigenfunction. Cyclicity forces all signs to be positive, hence the isometry is the identity. The constructed coefficient pairs are therefore not a port-preserving geometric symmetry. This is an existence argument, not a claim that a finite numerical grid certifies infinitely many modal overlaps.

\subsection{Sobolev separation and deterministic noise}\label{sec:minimax}
Take \(a_0=1\), \(\chi=\chi(x_1)\ne0\), and
\(\rho_N=\varepsilon_0(1+N)^{-s}\), \(s>0\), with
\(0<\varepsilon_0\leq\rho_*\) and \(\varepsilon_0\norm\chi_\infty\leq1/2\).
The coefficients are smooth, positive, and agree on the port region. On the normalized torus,
\begin{equation}\label{eq:separation}
\begin{aligned}
\norm{a_{N,+}-a_{N,-}}_{L^2}
&=\sqrt2\,\rho_N\norm\chi_{L^2},\\
\norm{a_{N,\pm}-1}_{H^s}&\leq C_s\varepsilon_0.
\end{aligned}
\end{equation}
Thus a fixed small Sobolev neighborhood contains pairs with polynomial coefficient separation and stretched-exponentially small full data gap.

To specify deterministic full-response noise, let
\[
\begin{gathered}
\mathcal B_r=\{f\in L^1(0,T;\R):\norm f_1\le r\},\\
\mathcal D_{T,r}=\ell^\infty(\mathcal B_r;C([0,T];\R)).
\end{gathered}
\]
An observation is \(Y_a+e\), with arbitrary \(e\in\mathcal D_{T,r}\) satisfying \(\norm e_{\mathcal D_{T,r}}\le\delta\). For a coefficient class \(\mathcal A\) such that \(Y_a\in\mathcal D_{T,r}\) for every \(a\in\mathcal A\), define
\begin{equation}\label{eq:minimax-risk}
\begin{aligned}
\mathcal R_\delta(\mathcal A)
&=\inf_{\widehat a:\mathcal D_{T,r}\to L^2(M)}
\ \sup_{a\in\mathcal A}\ 
\sup_{\norm e_{\mathcal D_{T,r}}\le\delta}\\
&\hspace{4em}\norm{\widehat a(Y_a+e)-a}_{L^2}.
\end{aligned}
\end{equation}
The observed map need not itself be an exact physical response.

\begin{corollary}[Stability and minimax obstruction]\label{cor:minimax}
In the Gevrey case \(\omega=\omega_{\tau,\alpha}\), fix \(0<\alpha<1\), \(\tau>0\), the profiles, horizon, and common input radius in Theorem~\ref{thm:instability}. On any admissible coefficient class \(\mathcal A\) containing the pairs \eqref{eq:separation}, with the common experiment \eqref{eq:data-distance} defined, no uniform estimate
\(\norm{a-\widetilde a}_{L^2}\leq C d_{T,r}(a,\widetilde a)^\gamma\)
holds for any \(\gamma>0\). The deterministic minimax risk satisfies
\begin{equation}\label{eq:minimax}
\mathcal R_\delta(\mathcal A)\ge
c\,[\log(C/\delta)]^{-s/\alpha}
\end{equation}
for all sufficiently small \(\delta>0\).
\end{corollary}
\begin{proof}
The ratio of the left side of the proposed H\"older bound to the right side diverges along \eqref{eq:separation}. For the noise bound choose
\(N\asymp[\tau^{-1}\log(C/\delta)]^{1/\alpha}\)
so the two full responses are within \(2\delta\). The midpoint of the two response maps differs from each by an admissible error in \(\mathcal D_{T,r}\) of norm at most \(\delta\). Every estimator therefore receives the same possible observation for two coefficients separated by \eqref{eq:separation}; its error on at least one is at least half that separation. This proves \eqref{eq:minimax}.
\end{proof}

The common input ball is proved for the constructed family. A bare low-regularity \(H^s\) ball is not used to assert a uniform forward existence theorem. The lower bound applies to larger model classes only when they contain the pairs and the same experiment is defined. It is a necessary lower bound, not an attained or optimal logarithmic rate. No hidden-coefficient uniqueness theorem is assumed.

These conclusions use the actual nonlinear map. Instability of a coefficient derivative alone would not imply them, as emphasized in the general instability literature~\cite{KRS}. Isaev's real-potential entropy pairs and explicit complex angular carrier provide useful precedents~\cite{Isaev}; here the real plus/minus pair and charge parity control all nonlinear orders in this particular wave experiment.

\section{Interpretation and verification scope}\label{sec:verification}
Exact determination uses amplitude and one-sided length derivatives over growing horizons. The fixed-horizon suppression estimate concerns coefficient recovery at known geometry; it asserts neither exact response equality nor exact nonlinear nonuniqueness. General injectivity for unordered hidden coefficients remains open. Ordered pairs satisfy Theorem~\ref{thm:ordered}; the conditional rates in Appendix~\ref{app:ordered} use seventh-derivative noise and an increasing horizon.

The full-response bound controls every real input in one common ball. Appendix~\ref{app:finite-jets} retains the smooth-profile finite-jet estimates and seventh-order normalization. Historical torus samples and six-site acquisition studies remain in the companion diagnostic note; they certify neither a continuum decay rate nor the full-response supremum. Finite-amplitude fitting consumes orders beyond those in Theorem~\ref{thm:geometry}.

The accepted Lean evidence comprises twelve modules and 227 ordinary printed axiom audits for finite observation-word algebra and specified Banach-space causal-response constructions. These branches are not formally joined to the manifold wave. The chronological bridge, geometric reconstruction, ordered-coefficient theorem, and instability estimates remain analytic. The companion formal-scope note preserves the hypotheses, source bindings, and compiler records. No new Lean compilation is claimed. The word checker verifies finite algebra and transcription. Historical blind assessment covers Original+DRE1 only, not the developed lineage or this manuscript.

Open questions include quantitative extraction costs, general hidden-coefficient injectivity, and recovery under stated experimental budgets. Neither minimal amplitude order nor a matching upper stability rate is established. Restricted-dictionary results require separate shape and conditioning assumptions.

\section{Research method and contributions}\label{sec:methods}
Mark Gladden conceived and directs the AbPh research program at EQP AI, built its prototype workflow, set the scientific and review objectives, and supervised manuscript development. OpenAI models contributed substantively to mathematical ideation, derivations, proofs, code, literature analysis, criticism, Lean work, and writing. These contributions went beyond language editing. Internal AI review and algebraic tests are research controls, not external human peer review. The author is responsible for the scientific claims and submission decisions.

This revision presents the retained findings through DRE11. The companion review records substantive edits and separates newly proposed implications. No candidate-specific resource total is inferred from incomplete records.

\section*{Acknowledgments and availability}
The author acknowledges the cited researchers and contributors to Lean and mathlib; citation implies no endorsement. The editable companion preserves the cumulative research source, accepted partial formal evidence, exact checks, figure code, and source maps. The private archive retains supplied and additional comparison copies with a source/version/URL/hash index. A public archive identifier has not yet been assigned.

\clearpage\onecolumn
\appendix
\renewcommand{\theequation}{\thesection\arabic{equation}}
\counterwithin*{equation}{section}
\input{appendices.tex}
\clearpage
\input{references.tex}

\end{document}

%% file: appendices.tex
\section{The finite observation certificate}\label{app:certificate}
In this appendix, brackets are formal Lie brackets. Start with two letters \(H,h\) and define
\[
p(x)=[x,H],\qquad R(x)=-[p(x),H],\qquad
K(x,y)=[p(x),[p(y),H]],\qquad
S(x,y)=[R(x),[R(y),H]].
\]
Set
\[
h_3=-\tfrac16[p(h),K(h,h)],\quad
\mathcal D=\tfrac16[K(h,h),H],\quad
h_c=[R(h),\mathcal D]-3R(h_3),
\]
and
\[
\mathcal W=\tfrac19\bigl([S(h,h),\mathcal D]-3S(h,h_3)-K(h,h_c)\bigr).
\]
These definitions depend only on \(H,h\). In a system with variable coefficient \(a\), the symbol \(h_3\) evaluates to \(h_{ab^3}\), not \(h_{b^3}\).

For a twelve-letter string \(w=X_1\cdots X_{12}\), let
\[
\mathcal R(w)=[X_1,[X_2,\ldots,[X_{12},h]\ldots]].
\]
The terminal measured \(h\) is not included in the string. Table~\ref{tab:certificate} gives the identity
\(\mathcal W=\sum_w c_w\mathcal R(w)\).
Every string has nine \(H\)'s and three \(h\)'s.

\input{certificate_table.tex}

There is an elementary exact verification of the table. Expand every bracket as \(XY-YX\) in the free associative algebra on \(H,h\), using rational coefficients. The formal definition of \(\mathcal W\) and the sum in the table give the same 462 nonzero associative-word coefficients. Equality in the free associative algebra verifies the Lie-polynomial identity, so substitution in every Lie algebra is valid. The supplied standard-library Python compiler constructs the rooted representation by rational elimination and independently re-expands it; a short publication verifier checks the saved table directly against the formal definition without solving for it again.

The finite Poisson interpretation of this certificate is also represented in the supplied accepted Lean branch. Neither the formal free-word identity nor an exact finite-dimensional test supplies the continuum differentiability assertion by itself; that assertion is the subject of Appendix~\ref{app:analytic-bridge}.

\section{The continuum observation and density lemmas}\label{app:analytic-bridge}
\subsection{Finite amplitude variations and fixed step inputs}
Fix a smooth closed manifold and smooth coefficients as in Section~\ref{sec:model}. Choose \(s>d/2\), and use the spectral Sobolev scale
\[
E_s=H^{s+1}(M)\times H^s(M).
\]
The positive elliptic operator \(A\) gives a strongly continuous bounded linear wave group on \(E_s\) on any finite time interval. The forcing vector is \((0,b)\). The nonlinear map
\((q,p)\mapsto(0,-aq^3)\)
is smooth from \(E_s\) to itself, because \(H^s(M)\) is an algebra and the coefficients are smooth. A local fixed-point argument in \(C([0,L];E_s)\) gives a solution germ for \(L^1\) temporal input on every fixed finite \(L\).

In this subsection write \(Z_n=D^nz(0)\) and \(Q_n=D^nq(0)\) for raw variations, to distinguish them from the homogeneous Taylor coefficients \(q_n\) in \eqref{eq:q7}. Differentiating at zero, the first variation \(Z_1[f]\) solves the linear forced equation. Each variation \(Z_n[f_1,\ldots,f_n]\), \(n>1\), solves the same linear wave equation with forcing given by a finite sum
\[
-a\!\!\sum_{\substack{I_1\sqcup I_2\sqcup I_3=\{1,\ldots,n\}\\
I_\nu\ne\varnothing}}
Q_{|I_1|}[f_{I_1}]\,Q_{|I_2|}[f_{I_2}]\,Q_{|I_3|}[f_{I_3}],
\]
where each ordered triple of nonempty disjoint subsets is counted once. This formula follows by differentiating the cubic product; it introduces no independent source profiles. The algebra estimate, Duhamel's formula, and induction prove \eqref{eq:Ln}. The same differentiated equation near zero gives continuous mixed amplitude derivatives. For each fixed collection of interval lengths, smooth temporal approximations therefore converge to the relevant indicator directions in the response derivative.

\subsection{Length derivatives on a Sobolev scale}
For constant continuation input \(\alpha\), the phase vector field is
\[
X_\alpha(q,p)=(p,-Aq-aq^3+\alpha b).
\]
It maps \(E_{s+1}\) smoothly into \(E_s\). Its state derivatives are
\[
\begin{aligned}
D_zX_\alpha[\delta q,\delta p]
&=(\delta p,-A\delta q-3aq^2\delta q),\\
D_z^2X_\alpha[\delta z_1,\delta z_2]
&=(0,-6aq\,\delta q_1\delta q_2),\\
D_z^3X_\alpha[\delta z_1,\delta z_2,\delta z_3]
&=(0,-6a\,\delta q_1\delta q_2\delta q_3),\qquad
\partial_\alpha X_\alpha=(0,b).
\end{aligned}
\]
Higher state derivatives and mixed state/input derivatives of \(X_\alpha\) vanish. Smooth data and the finite-order amplitude variations remain smooth on the short continuation intervals. Differentiating the actual equation successively in interval lengths therefore gives continuous derivatives on a sufficiently high finite Sobolev scale. Each application of \(A\) costs finitely many spatial derivatives; no bounded-generator claim on a single \(E_s\) is made. A reserve \(E_{s+26}\) suffices for the twelve length differentiations and the polynomial observations used here. At a fixed finite order, all terms are finite sums of products and applications of \(A\), so smooth data meet this reserve.

Let \(\Phi_\alpha^\tau\) denote the actual constant-input flow. The continuation output is
\[
F(\varepsilon,\alpha,\tau)
=h\!\left(\Phi_{\alpha_{12}}^{\tau_{12}}\circ\cdots\circ
\Phi_{\alpha_1}^{\tau_1}(z_{\varepsilon f}(L))\right).
\]
For \(\tau_i\geq0\), the required mixed derivatives extend continuously to a small nonnegative cube. The right derivative in each \(\tau_i\) acts on observables as
\(\mathscr D_{H-\alpha_i h}G=\{G,H-\alpha_i h\}\).
The chronological order gives
\(\mathscr D_{H-\alpha_1h}\cdots\mathscr D_{H-\alpha_{12}h}h\).
Since \(\mathscr D_X=-\operatorname{ad}_X\), twelve signs are positive; the three differentiated input terms \(-h\) supply the negative sign in \eqref{eq:chronological}.

At fixed positive lengths, \(\partial_\varepsilon^4\prod_{i\in I(w)}\partial_{\alpha_i}F|_{\varepsilon=\alpha=0}\)
is a value of the seventh Fr\'echet response derivative, with four identical prefix directions and three continuation indicators. Equality of the measured derivative extends to these fixed step directions by the preceding \(L^1\) estimate. Equality holds throughout the positive length cube; the existing mixed length derivatives and their boundary values must consequently agree. This order avoids differentiating moving steps as \(L^1\)-valued functions.

Finally, the actual prefix satisfies \(q_{\varepsilon f}(L)=\varepsilon v_f(L)+O(\varepsilon^3)\). Since \(\mathcal W\) is exactly quartic plus a constant, its fourth prefix derivative is \(24\int a^3b^4v_f^4\). A residual quadratic part would have introduced higher state variations. The exact cancellation is what excludes that error.

\subsection{Density without nonlinear controllability}
The endpoint map for the first variation is
\[
\mathcal V_L f=\int_0^L S(L-t)b f(t)\dd t.
\]
If two configurations are produced at different times, place their inputs at the end of a common longer interval, with zero input preceding each. Linearity then realizes their sum at that interval's endpoint. The union of these endpoint ranges is therefore a vector space.

For a fixed eigenmode \(\ell\), the \(k\)-th coefficient of the configuration in \eqref{eq:density} is
\[
\frac{2\omega_\ell\beta_k}{L\beta_\ell\omega_k}
\int_0^L\sin(\omega_\ell t)\sin(\omega_k t)\dd t
\longrightarrow\delta_{k\ell}.
\]
Its absolute value is bounded uniformly in \(L\) by
\(2\omega_\ell|\beta_k|/(|\beta_\ell|\omega_k)\).
Smoothness of \(b\) makes this dominating sequence square-summable after every fixed spectral Sobolev weighting. Dominated convergence proves convergence in every fixed Sobolev norm. If the data are initially defined only on compactly supported smooth temporal directions, approximate each time-reversed sinusoid at its fixed horizon in \(L^1\). The endpoint estimate gives the same closure.

Finite spectral sums are dense, so the endpoint configurations are dense. Choosing a Sobolev order above \(d/2\) makes the weighted quartic continuous, proving \eqref{eq:quartic-equality}. The limit first takes an amplitude derivative at each fixed direction and horizon. Neither a uniform bound on the direction norms nor exact nonlinear phase-space controllability follows.

\section{The marked global geometric completion}\label{app:marked}
This appendix gives the specific completion needed in Section~\ref{sec:geometry}, using classical wave unique continuation and distance representation~\cite{LaurentLeautaudUC,KOP,Helin,Lu}. Its purpose is to check the marking and the smooth potential, rather than to introduce a separate inverse-spectral theorem.

\subsection{Supported spaces from the recovered local map}
Let \(O_2\Subset E_2\) be a nonempty open coordinate patch, \(O_1=\tau(O_2)\), and take a small smooth metric ball \(B_1\Subset O_1\) with matched \(B_2=\tau^{-1}(B_1)\). For \(u\in C_c^\infty(B_1)\), \eqref{eq:localU} and local volume preservation show that the \(L^2(B_2)\) norm of \(Uu\) is already \(\norm u_{L^2(M_1)}\). Global unitarity forbids any additional norm outside \(B_2\). Density and the inverse map give
\begin{equation}\label{eq:support}
UL^2(B_1)=L^2(B_2).
\end{equation}
Intertwining \(A\) also intertwines \(S(t)\). Thus \(U\) carries endpoints of linear waves with smooth spacetime sources supported in \((0,t)\times B_1\) to the corresponding endpoint set for \(B_2\). These sources are a mathematical test class used after local geometry has been proved. They are not physical data assumed in Theorem~\ref{thm:geometry}.

\subsection{Approximate configuration controllability with a potential}
For a nonempty small smooth ball \(B\), set
\(\mathcal D(B,t)=\{x:\dist(x,B)<t\}\).
The closure of the linear configuration endpoints is
\begin{equation}\label{eq:reach}
\overline{\left\{\int_0^tS(t-s)F(s)\dd s:
F\in C_c^\infty((0,t)\times B)\right\}}^{L^2}
=L^2(\mathcal D(B,t)).
\end{equation}
Finite propagation gives the inclusion from left to right. To prove the other inclusion, suppose \(g\in L^2(M)\) annihilates all endpoints. By self-adjointness,
\(v(s)=S(s)g\) vanishes on \((0,t)\times B\). Its odd extension vanishes on \((-t,t)\times B\) and solves
\(v_{ss}+Av=0\).

The odd wave has the regularity
\[
v\in C(\R;H^1(M))\cap C^1(\R;L^2(M))
\subset H^1_{\rm loc}(\R\times M).
\]
The interior unique-continuation theorem
\cite[Theorem~3.24]{LaurentLeautaudUC} therefore applies directly to
\(v_{ss}-\Delta_gv+Vv=0\). Vanishing on \((-t,t)\times B\) implies vanishing where
\(\dist(x,B)<t-|s|\). For each compact
\(K\Subset\mathcal D(B,t)\), this region contains a time neighborhood of
\(\{0\}\times K\). The continuous \(L^2\) trace of \(v_s\) gives
\(g|_K=v_s(0)|_K=0\). Exhausting \(\mathcal D(B,t)\) proves \eqref{eq:reach}.

This uses approximate configuration controllability, with no exact phase-control or geometric-control assumption. The cited theorem allows a locally bounded scalar potential, so the smooth \(V\) here is included. Related potential-compatible boundary continuation and duality appear in
\cite[Theorem~2.3 and Lemma~2.4]{KOP}; the interior zero-potential formulation appears in \cite[Theorems~10--11]{Helin}. The direct interior theorem avoids introducing an artificial boundary or smoothing the annihilator.

\subsection{Distance multipliers}
Equations~\eqref{eq:support}--\eqref{eq:reach} give
\[
U L^2(\mathcal D(B_1,t))=L^2(\mathcal D(B_2,t)).
\]
Multiplication by positive \(\psi_j\) preserves supports; hence the unitary \(\mathcal U\) in the weighted spaces intertwines the associated orthogonal support projections.

Fix \(y\in O_1\) and \(z=\tau^{-1}(y)\). For any \(t>0\), choose \(0<r<t\) small enough that \(B(y,r)\) and \(B(z,r)\) are contained in their patches. The geodesic length-space identity
\[
\mathcal D(B(y,r),t-r)=B(y,t)
\]
therefore gives
\[
\mathcal U M_{\boldsymbol 1_{\{d_1(\cdot,y)<t\}}}
=M_{\boldsymbol 1_{\{d_2(\cdot,z)<t\}}}\mathcal U .
\]
Bounded functional calculus of these spectral projections yields
\begin{equation}\label{eq:distance-mult}
\mathcal U M_{r_{1,y}}=M_{r_{2,z}}\mathcal U,
\qquad r_{1,y}(x)=d_1(x,y),\quad r_{2,z}(x)=d_2(x,z).
\end{equation}

Distance functions with centers in a nonempty open set separate points. Indeed, if distinct \(x,x'\) had identical distance functions on \(O_1\), choose \(y\in O_1\) outside both cut loci and the two points. Such a choice is possible because cut loci have measure zero. At \(y\), equality of distance functions and their gradients gives the same minimizing initial direction and length to \(x,x'\); geodesic uniqueness forces \(x=x'\).

By Stone--Weierstrass, the real algebra generated by these functions and \(1\) is uniformly dense in \(C(M_1)\); the matched algebra is dense in \(C(M_2)\). Equation~\eqref{eq:distance-mult} gives
\(\mathcal U M_f=M_{\widetilde f}\mathcal U\)
for matching polynomials. Their uniform norms agree, since the multiplication-operator norms agree and the smooth positive weighted measures have full support. This also makes the polynomial correspondence well-defined when the same function has two polynomial presentations. Because \(\mathcal U1=1\), one has \(\mathcal U f=\widetilde f\).

The correspondence extends to an isometric unital algebra isomorphism
\(C(M_1)\to C(M_2)\). It is pullback by a homeomorphism
\(\Phi:M_2\to M_1\), agrees with \(\mathcal U\) on \(L^2\) by density, and agrees with \(\tau\) on the original patch. Smoothness preservation by \(\mathcal U,\mathcal U^{-1}\), tested with coordinate cutoffs, makes \(\Phi\) a diffeomorphism. Principal-symbol comparison in
\(\mathcal U\mathcal L_1=\mathcal L_2\mathcal U\)
makes it an isometry. Unitarity gives \(\Phi^*\mu_1=\mu_2\), and Riemannian volume preservation then gives
\(\psi_2=\psi_1\circ\Phi\). Thus the original \(U\) is the same global pullback, as required.

\section{Ordered recovery, limits, and conditional estimates}\label{app:ordered}
\subsection{Exponential probing without relaxation}
Let \(R_\kappa=(A+\kappa^2)^{-1}\), and set
\[
u_\sigma=R_\sigma b,\qquad
w_\sigma=R_{3\sigma}(a u_\sigma^3),\qquad
z_\sigma=R_{5\sigma}(a u_\sigma^2w_\sigma).
\]
The elementary Laplace identity
\[
\int_0^\infty e^{-\kappa t}S(t)\dd t=(A+\kappa^2)^{-1},
\qquad \kappa>0,
\]
applied successively to the two terms of \eqref{eq:q7} yields
\begin{equation}\label{eq:Jsigma}
J_\sigma(a)=\lim_{L\to\infty}J_{\sigma,L}(a)
=-9\ip{R_{7\sigma}b}{a u_\sigma^2z_\sigma}
-3\ip{R_{7\sigma}b}{a u_\sigma w_\sigma^2}.
\end{equation}
For fixed \(\sigma>0\), every omitted past tail decays exponentially. This is a limit of finite-horizon amplitude coefficients, not of finite-amplitude nonlinear trajectories over an infinite interval. The undamped wave itself need not approach an equilibrium.

As \(\sigma\downarrow0\), the positive spectral gap gives \(R_\kappa\to R=A^{-1}\). With \(u=Rb\), \(v=R(au^3)\), self-adjointness makes the chain and fork scalar terms equal:
\[
\ip u{a u^2R(a u^2v)}
=\ip{R(au^3)}{a u^2v}
=\int a u^2v^2=P(a).
\]
Thus \(J_0=-12P\), with raw seventh-derivative limit \(-12\cdot7!P=-60480P\). The diagonal input in this extraction is sufficient because only this one scalar is needed for the ordered theorem. It is not asserted to represent the complete multivariable transfer data.

\subsection{A cubic gap and its sharpness}
The scalar \(P\) is homogeneous of degree three. For \(h\geq0\), the polynomial \(t\mapsto P(a+th)\) has quadratic derivative. Exact midpoint integration gives
\[
P(a+h)-P(a)=DP(a+h/2)[h]+\tfrac14P(h).
\]
Lemma~\ref{lem:positive} proves that the first term is nonnegative. At \(a=-h/2\), the midpoint coefficient vanishes, so equality is attained. If an additional visible nonzero anchor is imposed, exact equality may be excluded, but it can be approached as that anchor vanishes.

For the fixed operator, there exists \(\gamma_R>0\) such that
\[
RF(x)\geq\gamma_R\int_M F\dd V
\qquad(F\geq0).
\]
One proof writes \(R=\int_0^\infty e^{-tA}\dd t\) and uses the positive continuous heat kernel on the compact set \(1\leq t\leq2\), \(x,y\in M\). Its minimum is positive. The spectral gap supplies convergence of the full integral.

Let \(m_u=\min_M u>0\). Then
\[
R(hu^3)\geq\gamma_Rm_u^3\norm h_{L^1},\qquad
P(h)\geq\gamma_R^2m_u^8\norm h_{L^1}^3.
\]
For an ordered pair this yields
\begin{equation}\label{eq:cubic-gap}
|J_0(a+h)-J_0(a)|
\geq3\gamma_R^2m_u^8\norm h_{L^1}^3.
\end{equation}
These are constants for fixed \(A,b,M\). In particular,
\(P_{\varepsilon b}(a)=\varepsilon^8P_b(a)\);
there is no uniform signal floor as the port strength tends to zero.

\subsection{A common visible anchor}
Suppose all compared coefficients equal a specified smooth \(a_{\rm vis}\not\equiv0\) on an open patch \(U\). Choose real \(\varphi\in C_c^\infty(U)\) with
\[
I=\int_U a_{\rm vis}u^3\varphi\dd V\ne0.
\]
For \(z=v/u\), set
\[
E(z)=\int_M\bigl(bz^2+2u|\nabla z|^2\bigr)\dd V.
\]
There is \(\lambda_E>0\) with \(E(z)\geq\lambda_E\norm z_2^2\). Otherwise a unit-\(L^2\) sequence of vanishing energy would converge, after compactness and the gradient bound, to a nonzero constant; the term involving nonzero \(b\) rules that out.
Self-adjointness and the support of \(\varphi\) give
\[
I=\ip{A(uz)}\varphi=\ip z{uA\varphi},
\qquad E(z)\geq\lambda_E I^2/\norm{uA\varphi}_2^2.
\]
Use the resolvent floor in \eqref{eq:G} to obtain
\[
G_a(x)\geq
c_U:=\frac{m_u^3\gamma_R\lambda_E I^2}{\norm{uA\varphi}_2^2}>0.
\]
The denominator is nonzero because \(A\) is invertible and \(\varphi\ne0\).
An ordered segment with this same anchor retains \(I\), so
\begin{equation}\label{eq:anchor}
|J_0(a_2)-J_0(a_1)|
\geq12c_U\norm{a_2-a_1}_{L^1}.
\end{equation}
This is a one-sided inverse bound for the limiting scalar on a specified anchored class. It is not a uniform Lipschitz estimate for noisy geometric reconstruction or unordered full-response comparisons.

\subsection{Finite horizon and derivative-data error}
Fix \(A,b,M\) and a Sobolev order \(\ell>d/2+2\). Suppose
\(\norm{a_i}_{H^\ell}\leq B_0\).
Translate the exponentially weighted input to \([-L,0]\), and compare cutoff and infinite-past coefficient recursions \(q_n^L,q_n^\infty\) for \(n=1,3,5,7\). With
\(\alpha_n=(3n-1)/2\), induction from the bounded sine propagator and the algebra estimate gives
\[
\begin{aligned}
\norm{q_n^L(t)}_{H^\ell}+\norm{q_n^\infty(t)}_{H^\ell}
&\leq C_n\sigma^{-\alpha_n}e^{n\sigma t},\\
\norm{q_n^L(t)-q_n^\infty(t)}_{H^\ell}
&\leq C_n\sigma^{-\alpha_n}e^{-\sigma L}e^{(n-1)\sigma t},
\qquad -L\leq t\leq0,\quad0<\sigma\leq1.
\end{aligned}
\]
For a cubic term \(i+j+k=n\), the three factors contribute the power
\(\sigma^{-(3n-3)/2}\); time integration supplies one more \(\sigma^{-1}\).
For the difference, telescope the three factors. The one difference factor lowers the total exponential from \(e^{n\sigma t}\) to \(e^{(n-1)\sigma t}\) and contributes \(e^{-\sigma L}\). The omitted infinite-past term is no larger on \([-L,0]\). These are finite recursions, so the constants depend on the fixed coefficient bound, not on \(L,\sigma\).

At order seven this gives
\[
|J_{\sigma,L}-J_\sigma|\leq C\sigma^{-10}e^{-\sigma L}.
\]
The resolvent identity
\(R_{k\sigma}-R=-k^2\sigma^2 R_{k\sigma}R\)
in \eqref{eq:Jsigma} gives \(|J_\sigma-J_0|\leq C\sigma^2\), and hence
\begin{equation}\label{eq:cutoff}
|J_{\sigma,L}(a)-J_0(a)|
\leq C\bigl(\sigma^2+\sigma^{-10}e^{-\sigma L}\bigr).
\end{equation}

Suppose the raw seventh response functionals at time \(L\) differ by at most \(\epsilon\) in operator norm \((L^1(0,L))^7\to\R\).
Since \(\norm{f_{\sigma,L}}_1\leq\sigma^{-1}\), their \(J_{\sigma,L}\) values differ by at most \(\epsilon\sigma^{-7}/7!\). For a pointwise ordered pair \(a_1,a_2\), Equations~\eqref{eq:cubic-gap}--\eqref{eq:cutoff} therefore give
\[
\norm{a_2-a_1}_{L^1}
\leq C\bigl(\sigma^2+\sigma^{-10}e^{-\sigma L}
+\epsilon\sigma^{-7}\bigr)^{1/3}.
\]
For a pointwise ordered pair with a specified common anchor, replace the exponent \(1/3\) by \(1\).
Taking \(\sigma=\epsilon^{1/9}\) and
\(L\geq12\sigma^{-1}\log(1/\sigma)\)
gives respectively \(C\epsilon^{2/27}\) and \(C_U\epsilon^{2/9}\).
The noise bound must hold at that chosen, increasing horizon. Estimating a seventh derivative from raw finite-amplitude data would add its own bias and noise amplification. These conditional estimates assert neither that such derivative data are operationally available nor that a fixed-horizon inverse is H\"older stable.

\section{Admissible Gevrey ports for the instability construction}\label{app:generic}
Fix \(0<\alpha<1\) and \(\tau>0\). Work in the real Banach space
\(\W_{\tau,\alpha}:=\W_{\omega_{\tau,\alpha}}\).
The Fourier weight implies smoothness. Smooth nonzero bumps supported in any prescribed open stripe can be chosen in a slightly stronger Gevrey class, and hence belong to this fixed weighted space~\cite{KRS}.

\subsection{Simple spectrum in the fixed weighted class}
Restrict potentials to an open ball with \(\norm V_\infty<\mu/2\); every operator \(A=\mu-\Delta+V\) there is strictly positive. For each \(K\), the condition that its first \(K\) eigenvalues are simple is open under bounded potential perturbation.

For density, consider a real eigenspace with orthonormal basis \(e_1,\ldots,e_m\). The vectors
\(\mathbf e(x)=(e_1(x),\ldots,e_m(x))\)
span \(\R^m\); otherwise a nonzero linear combination of eigenfunctions would vanish everywhere. Choose finitely many independent evaluation vectors. A sum of their rank-one outer products with successively sufficiently small positive coefficients is positive definite with distinct eigenvalues: each added independent vector splits a new one-dimensional eigenvalue from the remaining kernel while preserving previously opened gaps.

Approximate the corresponding point measures by smooth real multiplication perturbations, then approximate their finitely many compressed matrix elements by real trigonometric polynomials. Simplicity is open in the finite matrix space, so a polynomial perturbation has simple compression on the eigenspace. Its weighted norm is finite. Multiplication by an arbitrarily small scalar makes the perturbation arbitrarily small in the fixed Banach norm, while bounded self-adjoint perturbation theory splits the eigencluster according to the distinct first-order compressed eigenvalues. Treating finitely many relevant clusters and preserving existing gaps proves density for each \(K\).

Baire category produces one potential with entirely simple spectrum in the chosen weighted ball. Generic simplicity is classical~\cite{Albert}; an abstract bounded-potential splitting criterion is given by Chatzakou and Helffer~\cite[Theorem~2.14]{ChatzakouHelffer}. The argument above checks splitting within the particular fixed Gevrey space. It does not assume that every smooth bump lies in that space or that all bumps have a common weighted norm.

\subsection{A nonnegative cyclic port with an open zero region}
Fix that potential, and choose a closed longitudinal stripe \(K\) with nonempty interior and open complementary stripe. The cone
\[
\mathcal C_K=\{b\in\W_{\tau,\alpha}: b\text{ is real},\
b\geq0,\ \supp b\subset K\}
\]
is a complete metric space. For each real eigenfunction \(e_j\),
\(\{b\in\mathcal C_K:\ip b{e_j}\ne0\}\)
is relatively open. It is dense: unique continuation prevents \(e_j\) from vanishing on the stripe interior, so some small open set there has a strict sign. Add an arbitrarily small nonnegative Gevrey bump on that set to perturb any zero overlap.

Intersect these countably many open dense sets. A resulting port has every modal overlap nonzero and is therefore cyclic for the simple-spectrum operator. It is nonnegative and nontrivial; dividing by its positive integral gives \(\int b=1\) if desired. Choose a real nonzero \(\chi(x_1)\) in the complementary stripe. With \(a_0=1\) and \(\rho_*\norm\chi_\infty\leq1/2\), all coefficients \eqref{eq:pair} are positive and agree with the baseline on the entire port region.

This constructs admissibility at the continuum level. It does not certify a particular numerical port, does not provide quantitative lower bounds on its infinitely many overlaps, and does not identify this generic torus model with the distinct product-model ports in the deferred finite-band constructions.

\subsection{Interpretation of the data norm and finite channels}
The charge proof applies to a fixed finite family of source and receiver profiles in the same \(\W_{\tau,\alpha}\), with a summed \(L^1\) input budget. A corresponding bound replaces \(B^4\) by a source-norm cube times a receiver norm. Thus finitely many fixed Gevrey channels still do not supply a uniform H\"older estimate on a class containing the carrier pairs.

For arbitrary smooth profiles, polynomial weights instead give superalgebraic suppression of each fixed finite collection of response derivatives. A single nonlinear input radius valid for all polynomial weights is not inferred. The output norm remains \(C[0,T]\), rather than a norm controlling arbitrarily many time derivatives. Both distinctions matter because differentiating or rescaling measurements also changes their error budget.

For a sufficiently short horizon, finite propagation can make some hidden changes exactly unobserved. The theorem does not require or prove a nonzero gap. Its force is that the same construction gives the stated suppression for each prescribed large finite horizon as well, with \(N\)-independent constants at that horizon.

\section{Finite jets and the seventh-order normalization}\label{app:finite-jets}
The same modulation estimate yields a separate finite-jet bound for merely smooth profiles. The number of ordered ternary trees with \(m\) nonlinear vertices is
\[
C_m=\frac1{2m+1}\binom{3m}{m}.
\]
After subtracting the sign pair, only odd numbers of hidden vertices remain. Each has nonzero odd net carrier. Counting vertices, leaves, and raw mixed labels gives
\begin{equation}\label{eq:jet}
\begin{aligned}
&\norm{D^{2m+1}Y_+(0)-D^{2m+1}Y_-(0)}
 _{(L^1)^{2m+1}\to C}\\
&\quad\leq
\frac{(2m+1)!C_m T^mM^{3m+1}B^{2m+2}}{\omega(Ne_2)}\\
&\qquad\times\bigl[(A_0+\rho_NX)^m-(A_0-\rho_NX)^m\bigr],
\end{aligned}
\end{equation}
where \(M=M_\omega(T)\).
The final bracket means its nonnegative odd-power expansion, even if \(A_0-\rho_NX<0\). In particular,
\begin{equation}\label{eq:seventh-bound}
\begin{aligned}
&\norm{D^7Y_+(0)-D^7Y_-(0)}\\
&\quad\leq
\frac{120960\,T^3M^{10}B^8}{\omega(Ne_2)}
\bigl(3A_0^2\rho_NX+\rho_N^3X^3\bigr).
\end{aligned}
\end{equation}
Here \(120960=2\cdot12\cdot7!\), and both interaction patterns in \eqref{eq:q7} are included. Polynomial weights of any fixed order prove superalgebraic suppression of each prescribed finite set of jets for smooth fixed profiles. They do not give a common nonlinear radius for every polynomial weight.

These estimates concern a prescribed finite set of derivative orders. The full-response conclusion instead follows from the common fixed-point ball in Section~\ref{sec:instability}. Historical sampled seventh derivatives are preserved in the companion diagnostic note and are not used in either proof.

%% file: certificate_table.tex
\begin{table}[htbp]
\centering\small
\begin{tabular}{@{}lr@{\hspace{2em}}lr@{\hspace{2em}}lr@{}}
\toprule
Word $w$ & $c_w$ & Word $w$ & $c_w$ & Word $w$ & $c_w$ \\
\midrule
\texttt{HHHhHhHHhHHH} & $-1/54$ & \texttt{HhHHHhHhHHHH} & $-1/54$ & \texttt{hHHHhHHhHHHH} & $-1/54$ \\
\texttt{HHHhHhHhHHHH} & $1/27$ & \texttt{HhHHHhhHHHHH} & $-13/54$ & \texttt{hHHHhHhHHHHH} & $-1/9$ \\
\texttt{HHHhHhhHHHHH} & $-1/54$ & \texttt{HhHHhHHhHHHH} & $-107/54$ & \texttt{hHHHhhHHHHHH} & $7/54$ \\
\texttt{HHHhhHHhHHHH} & $1/54$ & \texttt{HhHHhHhHHHHH} & $49/18$ & \texttt{hHHhHHHhHHHH} & $-13/54$ \\
\texttt{HHHhhHhHHHHH} & $-1/27$ & \texttt{HhHHhhHHHHHH} & $-20/27$ & \texttt{hHHhHHhHHHHH} & $2/3$ \\
\texttt{HHHhhhHHHHHH} & $1/54$ & \texttt{HhHhHHHhHHHH} & $83/54$ & \texttt{hHHhHhHHHHHH} & $-13/27$ \\
\texttt{HHhHHHhHhHHH} & $-1/6$ & \texttt{HhHhHHhHHHHH} & $-17/9$ & \texttt{hHHhhHHHHHHH} & $1/18$ \\
\texttt{HHhHHHhhHHHH} & $1/6$ & \texttt{HhHhHhHHHHHH} & $11/54$ & \texttt{hHhHHHhHHHHH} & $1/2$ \\
\texttt{HHhHHhHHhHHH} & $7/18$ & \texttt{HhHhhHHHHHHH} & $4/27$ & \texttt{hHhHHhHHHHHH} & $-73/54$ \\
\texttt{HHhHHhHhHHHH} & $-1/2$ & \texttt{HhhHHHhHHHHH} & $-29/27$ & \texttt{hHhHhHHHHHHH} & $7/6$ \\
\texttt{HHhHHhhHHHHH} & $1/9$ & \texttt{HhhHHhHHHHHH} & $13/6$ & \texttt{hHhhHHHHHHHH} & $-17/54$ \\
\texttt{HHhHhHHhHHHH} & $-1/3$ & \texttt{HhhHhHHHHHHH} & $-38/27$ & \texttt{hhHHHHhHHHHH} & $-5/27$ \\
\texttt{HHhHhHhHHHHH} & $5/9$ & \texttt{HhhhHHHHHHHH} & $17/54$ & \texttt{hhHHHhHHHHHH} & $13/27$ \\
\texttt{HHhHhhHHHHHH} & $-2/9$ & \texttt{hHHHHhHhHHHH} & $1/18$ & \texttt{hhHHhHHHHHHH} & $-11/27$ \\
\texttt{HhHHHhHHhHHH} & $7/27$ & \texttt{hHHHHhhHHHHH} & $-1/18$ & \texttt{hhHhHHHHHHHH} & $1/9$ \\
\bottomrule
\end{tabular}
\caption{Exact rooted-word coefficients. Strings run from the outermost bracket to the innermost one; a final measured \(h\) is appended as defined in the text.}
\label{tab:certificate}
\end{table}